\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,booktabs,mathtools,xcolor,hyperref,url}
\calclayout
\definecolor{ink}{rgb}{0.03,0.21,0.32}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={The sharp multiplicity at one for polynomials with unimodular coefficients},pdfauthor={Jon McBee}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]

\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{definition}

\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\id}{\mathbf 1}

\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\ran}{\operatorname{ran}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\title[Multiplicity at one]{The sharp multiplicity at one for polynomials with unimodular coefficients}
\author{Jon McBee}
\thanks{Independent Researcher, Coracle. ORCID \href{https://orcid.org/0009-0000-7524-4470}{0009-0000-7524-4470}. Unrefereed preprint.}
\date{December 13, 2026}
\newcommand{\T}{\mathbb T}

\newcommand{\diag}{\operatorname{diag}}

\newcommand{\N}{\mathbb N_0}
\newcommand{\D}{\mathcal D}
\newcommand{\sinc}{\operatorname{sinc}}
\newcommand{\cost}{\mathcal C}
\newcommand{\length}{\mathcal M}
\newcommand{\area}{a_{\rm c}}

\begin{document}

\begin{abstract}
For $N$ coefficients of modulus one, the maximum order of vanishing at
$1$ is $(\pi/2+o(1))\sqrt N$. The constant is unchanged if only the
constant term has to have modulus one and the other coefficients may
lie in the closed unit disk. Near the maximum the normalized coefficients
at each end of a unimodular polynomial converge to the signs that
change at the positive squares. Below the threshold we can prescribe
a nonreal geometric progression of phases and keep the total squared
change bounded as $N$ grows. We identify its optimal limiting cost by
a one-sided problem with a singular inner divisor. The main step converts
a real sign sequence with a gap in a cosine series into exact finite
complex phases with many vanishing moments.
\end{abstract}
\maketitle

\section{Statement and context}

For $N\ge1$ let $\length(N)$ be the largest order of vanishing at $1$
among polynomials
\[
             F(X)=\sum_{j=0}^{N-1}u_jX^j,\qquad |u_j|=1 .
\]
Let $\length_*(N)$ be the corresponding maximum with $|u_0|=1$ and
$|u_j|\le1$ for $1\le j<N$. In the second problem leading zeros are
allowed. Both maxima exist since the possible orders are integers
between $0$ and $N-1$.

\begin{theorem}\label{main}
With $N$ denoting length, one has
\[
  \lim_{N\to\infty}\frac{\length(N)}{\sqrt N}
   =\lim_{N\to\infty}\frac{\length_*(N)}{\sqrt N}=\frac{\pi}{2}.
\]
In fact $\length_*(N)<(\pi/2)\sqrt N$ for all sufficiently large $N$.
If a sequence in the disk class has orders $m$ with
$m/\sqrt N\to\pi/2$, then for each fixed $j\ge0$,
\[
          u_j/u_0 \longrightarrow y_j:=(-1)^{\lfloor\sqrt j\rfloor}.
\]
If $|u_{N-1}|=1$ as well, then
$u_{N-1-j}/u_{N-1}\to y_j$ too.
\end{theorem}

Erd\'elyi \cite[Problem 2.4 in the manuscript, Problem 3 in print]{E}
asked about the unimodular maximum, mentioning logarithmic growth
as a possibility. His degree is $N-1$. For the larger class, Borwein,
Erd\'elyi and K\'os \cite[Theorems 2.4 and 2.5]{BEK} already established
the square-root scale. Krasikov \cite[Theorem 3, (14)]{K} gives an
upper coefficient $2\sqrt{\log 2}$. See also \cite{E2} for norm
constraints. Theorem~\ref{main} determines the leading constant and
achieves it with all moduli one. We do not establish a matching
finite lower bound with all coefficients in $\{1,-1\}$.

There is a finer question. Let $\xi\in\T=\{w:|w|=1\}$ satisfy
$\xi^2\ne1$, and write $z_j=\xi^j$. Among unimodular arrays giving
order at least $m$, minimize
\[
     C_{N,m}(\xi)=\min\sum_{j<N}|u_j-z_j|^2 ,
\]
with value $+\infty$ if none exist. Rotation by a common phase shows
that, in the feasible case, this is $2(N-\max |F(\bar\xi)|)$.
For $a\ge0$ let
\[
 S_a(w)=\exp\!\left(-\frac{a(1+w)}{2(1-w)}\right),\qquad |w|<1,
\]
and let $H^2$ denote the space of analytic functions in the disk with
square summable Taylor coefficients. Define
\begin{equation}\label{eq:C}
 \cost_a(\xi)=\inf\left\{
 \sum_{j\ge0}|U_j-z_j|^2:
 |U_j|=1,\quad (1-\xi w)\sum_{j\ge0}U_jw^j\in S_a H^2
 \right\}.
\end{equation}

\begin{theorem}\label{costth}
If $N\to\infty$ and $m=m_N\ge0$ is integral with $m^2/N\to a<\infty$,
then
\[
                       C_{N,m}(\xi)\longrightarrow 2\cost_a(\xi).
\]
The one-sided cost is continuous and nondecreasing in $a$ in the
extended sense. It is finite exactly for $0\le a<\area:=\pi^2/4$.
Whenever finite, the infimum is attained. Moreover, for each fixed
$\xi$ as above, near the endpoint from below,
\begin{equation}\label{eq:costlower}
                      \cost_a(\xi)\gg (\pi-2\sqrt a)^{-2}.
\end{equation}
For every pair $U^+,U^-$ of finite-cost solutions of the one-sided
constraints, there are unimodular arrays $U^{(N)}$ for all sufficiently
large $N$ giving order at least $m$ at $1$ and satisfying
\[
 J_N(U^{(N)}-z^{(N)}) \longrightarrow
       (U^+-z,U^--z)\quad\text{in }\ell^2\oplus\ell^2 .
\]
Here $z^{(N)}=(\xi^j)_{j<N}$ and $J_N$ is the two-end isometry
of Section~\ref{sec:projections}.
\end{theorem}

Thus for every $0<c<\pi/2$, every sufficiently large $N$ admits
multiplicity at least $\lfloor c\sqrt N\rfloor$ with bounded total
squared change. This conclusion is uniform in $N$ for fixed $c,\xi$.
Conversely, at the limiting ratio $\pi/2$ the cost diverges. It can
diverge arbitrarily slowly in the following sense. For any given
$B_N\to\infty$ choose $c_i\uparrow\pi/2$ and successive length
thresholds beyond which each fixed $c_i$ is achievable within budget
$B_N$. Between thresholds use the last admitted $c_i$.

\subsection*{Outline}
There are three distinct issues.
\begin{enumerate}
\item Sampling even bandlimited functions at $\sqrt j$ gives exact
cancellations for the square signs. A test of total absolute mass
two, half at zero, forces these signs at the critical frequency.
Elementary polynomial approximation gives the limiting upper bound.
The strict finite upper estimate is proved in the appendix.
\item The polynomial moment projections have a limit at each end in
a Laguerre basis. The single-end spectral limit is classical
\cite[Theorem 6.5]{BO}. We control the geometric phases, which are
outside $\ell^2$, and the real differential in the required stronger
norms. This gives the exact limit of the costs, allowing infinity.
\item Real signs alone have a degenerate phase differential.
An alternating imaginary perturbation, vanishing to high order near
the initial indices, creates a lower bound for that differential.
Its error in the moments is small enough for exact correction.
We then join this solution to geometric phases while preserving both
the moment and differential estimates.
\end{enumerate}

\section{Square signs and the upper bound}\label{sec:dual}

Call a function a test of bandwidth $\sigma$ if it is even and entire
and for each $L\ge0$ it satisfies
\begin{equation}\label{eq:pw}
 |h(v)|\le C_L(1+|v|)^{-L}e^{\sigma|\Im v|}\qquad(v\in\CC).
\end{equation}
Equivalently it is the Fourier transform of an even smooth density
supported on $[-\sigma,\sigma]$, with angular frequencies. We only
need the elementary implications by contour shift and integration
by parts.

\begin{lemma}\label{lem:dual}
For every test of bandwidth below $\pi$,
\begin{equation}\label{eq:square}
                      \sum_{j\ge0}y_j h(\sqrt j)=0 .
\end{equation}
If a sequence with $v_0=1$, $|v_j|\le1$ satisfies these identities
in place of $y$, then $v=y$.
\end{lemma}
\begin{proof}
Form $G(w)=\sum_{j\ge0}h(\sqrt{w^2+j})$. Each term is entire by
evenness. For $v^2=w^2+j$ one has $|\Im v|\le|\Im w|$ and
$|\Re v|\ge|\Re w|$, by the triangle and reverse triangle inequalities.
For $j>2|w|^2$ also $|v|\ge\sqrt{j/2}$. These estimates prove local
uniform convergence. Splitting at $2|w|^2$ gives for every $L$
\[
 |G(w)|\le C'_L (1+|w|)^2(1+|\Re w|)^{-L} e^{\sigma|\Im w|}.
\]
On each horizontal strip $G$ decreases rapidly and so do its real-axis
derivatives by Cauchy's formula. Shifting contours gives Fourier support
in $[-\sigma,\sigma]$. Poisson summation at the odd multiples of $\pi$
therefore gives
\[
 0=\sum_{k\in\mathbb Z}(-1)^kG(k)
   =\sum_{j\ge0}\left(1+2\sum_{1\le k\le\sqrt j}(-1)^k\right)h(\sqrt j).
\]
The rearrangement is absolute since the multiplicities are
$O(1+\sqrt j)$. This proves \eqref{eq:square}.

For $l\ge1$ integral define
\begin{equation}\label{eq:test}
 H_l(v)=\frac{\sinc(\pi v)}{1-v^2/l^2}
       =\frac1{2\pi}\int_{-\pi}^{\pi}(1-(-1)^l\cos(lt)) e^{itv}\,dt ,
             \qquad \sinc x=\frac{\sin x}{x}.
\end{equation}
All removable values are taken by continuity, in particular $H_l(0)=1$
and $H_l(l)=(-1)^{l+1}/2$. The formula follows by expanding the
cosine. Both $v$ and $y$ annihilate these samples. Indeed use
$H_l((1-\epsilon)w)\psi(\epsilon w)$ with $\psi$ the Fourier transform
of a smooth even probability density supported in $(-1,1)$.
Convolution gives a smooth density of bandwidth strictly below $\pi$,
and the real samples are dominated by $C_l(1+j)^{-3/2}$ for
$0<\epsilon<1/2$. Let $\epsilon\downarrow0$.

For $j\ge1$ we have $y_jH_1(\sqrt j)=-|H_1(\sqrt j)|$. Hence
\begin{equation}\label{eq:mass}
 \sum_{j\ge1}|H_1(\sqrt j)|=1,\qquad
 \sum_{j\ge1}|H_1(\sqrt j)|(1-y_j\Re v_j)=0 .
\end{equation}
Every summand on the right is nonnegative. The disk constraint
forces $v_j=y_j$ except possibly at $j=l^2$, $l\ge2$. Subtract the
identities for $H_l$. Its nonzero value at $l$ isolates the remaining
coefficient $v_{l^2}$, proving uniqueness.
\end{proof}

\begin{lemma}\label{lem:approx}
Let $h$ be even entire with $|h(v)|\le C e^{\sigma|\Im v|}$,
and $m\ge1$. For every $s>0$ there is a polynomial $q$ of degree
less than $m$ such that
\[
 \max_{0\le j<N}|h(\sqrt j)-q(j)|
     \le\frac{2C}{1-e^{-s}}\exp\{\sigma\sqrt N\sinh s-2ms\}.
\]
\end{lemma}
\begin{proof}
Take the Laurent series of $h(\sqrt N(w+w^{-1})/2)$.
On $|w|=e^s$, Cauchy's estimate for index $k\ge0$ is
$C\exp(\sigma\sqrt N\sinh s-ks)$. Opposite coefficients agree and
odd coefficients vanish. Keep indices $|k|<2m$. On $w=e^{i\theta}$
this is a polynomial in $\cos^2\theta$ of degree below $m$.
Put $\cos\theta=\sqrt{j/N}$ and sum the two geometric tails.
\end{proof}

By the falling factorial basis, order at least $m$ is equivalent to
$\sum_{j<N}u_j q(j)=0$ for every polynomial $q$ of degree less than
$m$. If $\liminf m/\sqrt N\ge\pi/2$, Lemma~\ref{lem:approx} with
small fixed $s>0$ gives exponentially small error in $\sqrt N$ for
each test of bandwidth below $\pi$. Thus every coordinatewise limit
after normalizing the constant term annihilates the tests by absolute
summability. Compactness and Lemma~\ref{lem:dual} prove the profile
claim, also after reversing when the last coefficient has modulus one.
Reversal preserves multiplicity since $X\mapsto1/X$ is locally
invertible at $1$.

If $m/\sqrt N$ exceeded $\pi/2$ by a fixed positive amount along a
subsequence, the same approximation would apply to
$H_1(v)\sinc^2(\eta v/2)$ for a sufficiently small fixed $\eta>0$.
This function has exponential bound with $\sigma=\pi+\eta$ and
$C=1$. By \eqref{eq:mass} the absolute sample sum after zero is
strictly below one, already by the strict loss at $j=1$. This
contradicts the normalized moment equations. We have proved the
upper limit in Theorem~\ref{main}.

\section{A projection at each end}\label{sec:projections}

We use the coefficient model $\ell^2=\ell^2(\N,\CC)$ of $H^2$,
with $\N=\{0,1,\ldots\}$. The real Hilbert structure always uses
the real part of the complex inner product.

\subsection{The Laguerre model}
Let $e_j$ denote the coordinate vectors. The map
$e_j\mapsto\phi_j$ is unitary from $\ell^2$ to $L^2(0,\infty)$, where
\begin{equation}\label{eq:gen}
 \phi_j(t)=e^{-t/2}\sum_{l=0}^j\binom jl\frac{(-t)^l}{l!},
 \qquad
 \sum_{j\ge0}w^j\phi_j(t)=\frac{S_t(w)}{1-w},\qquad |w|<1 .
\end{equation}
Indeed the series follows by binomial summation. Integrating the
product of two generating functions with variables $w,v$ gives
$1/(1-wv)$, proving orthonormality by comparison near the origin
where exponential domination applies. The series now converges in
$L^2$ throughout the disk to its pointwise sum. Orthogonality to all
$\phi_j$ forces the Laplace transform to vanish on the right half-plane
by \eqref{eq:gen}. Fourier uniqueness after exponential damping
proves completeness.

In these coordinates let $P_a$ be multiplication by $\id_{[0,a]}$ and
write $K_a=\ran P_a$. Translation to the right by $a$ with zero fill
corresponds to multiplication by $S_a$ on $H^2$, by integrating
\eqref{eq:gen} against the translated function. Thus
$K_a=H^2\ominus S_aH^2$ in Taylor coordinates. The matrix of $P_a$
is real. The Abel limit
\begin{equation}\label{eq:abel}
 k_a(\xi)=\lim_{\tau\uparrow1}P_a\big((\tau\xi)^j\big)_{j\ge0}
 \quad\longleftrightarrow\quad
 \id_{[0,a]}(t)\frac{S_t(\xi)}{1-\xi}
\end{equation}
exists in norm by uniform convergence of the generating functions on
the bounded interval for $\xi\in\T\setminus\{1\}$. Write $k_a=k_a(\xi)$
where the argument is understood. Its Taylor representative is
\[
              k_a(w)=\frac{1-S_a(\xi)S_a(w)}{1-\xi w}
\]
by integration on $[0,a]$. Consequently, when $u=U-z\in\ell^2$,
the constraint of \eqref{eq:C} is equivalent to
\begin{equation}\label{eq:limit}
                              P_au=-k_a .
\end{equation}
Indeed it says $(1-\xi w)(u+k_a)\in S_aH^2$. Divide by
$1-\tau\xi w$ first, preserving the subspace for $0<\tau<1$.
The ratios $(1-\xi w)/(1-\tau\xi w)$ are bounded by two on the
circle and converge to one almost everywhere. Norm convergence and
closedness give $u+k_a\in S_aH^2$. The converse is immediate.

\subsection{The finite projection}
Let $Q_N$ project orthogonally onto the space $V_N$ of polynomial
sequences of degree below $m=m_N$ on the grid $0,\ldots,N-1$.
Its matrix is real and the finite constraint is $Q_N u=0$ for the
array of coefficients $u$. In this and the next sections
$m^2/N\to a<\infty$ and $m\le N$, as holds eventually.
Let $I_N$ embed the array into $\ell^2\oplus\ell^2$ by reading its
first $\lceil N/2\rceil$ entries from the left and the remaining
entries from the right, padding both by zeros.

\begin{lemma}\label{lem:strong}
One has $I_NQ_NI_N^*\to P_a\oplus P_a$ strongly.
\end{lemma}
\begin{proof}
We give the argument including the cross terms. Set
\[
 b_j=\frac{(j+1)(N-1-j)}N,\quad
 (\Delta p)_j=p_{j+1}-p_j,\quad
 L_N=\Delta^*\diag(b_j)_{0\le j<N-1}\Delta .
\]
With missing edge weights taken as zero, the action is
$b_{j-1}(p_j-p_{j-1})+b_j(p_j-p_{j+1})$. Substitution of $j^k$
gives leading term $k(k+1)j^k/N$ and only lower powers besides it.
By self-adjointness the orthogonal polynomial of degree $k$ is an
eigenvector with this eigenvalue. Thus $Q_N$ is the spectral projection
on $[0,m^2/N)$.

At each end, diagonal entries of $L_N$ converge to $2j+1$ and
entries connecting $j$ to $j+1$ to $-(j+1)$. These are the entries
of multiplication by $t$ by the Laguerre recurrence, also obtained
by differentiating \eqref{eq:gen} in $w$. For any fixed vector with
finite support at the two ends the moments of its spectral measures
therefore converge to those for the two copies of multiplication
by $t$. A tridiagonal path of bounded length cannot cross between the
supports for large $N$.

The measures have eventually constant mass, bounded first moment
and uniformly bounded moments of every fixed order. Hence they are
tight, and every weak limit has the prescribed moments by uniform
integrability. The candidate limit has density a polynomial times
$e^{-t}$ on the positive half-line. Its moments determine it, since
any positive measure with those moments also has an exponential
moment at each rate below one by monotone convergence and hence the
same Laplace transform. There is no atom at $a$, including when $a=0$.
It follows that the moving interval gives convergence of quadratic
forms. Polarization and density give weak operator convergence.
The operators and their limit are projections, so the norms of their
values converge as well, proving strong convergence.
\end{proof}

From now on $J_N$ denotes $I_N$ followed on the second copy by
conjugation times $\xi^{N-1}$. This real isometry sends the geometric
phases to initial segments of the same sequence $z$ on both copies.
With adjoints taken over the reals,
\begin{equation}\label{eq:strong}
          \Pi_N=J_NQ_NJ_N^* \longrightarrow \Pi=P_a\oplus P_a
                   \qquad\text{strongly}.
\end{equation}
Indeed the changes of convention commute with $\Pi$, and the orbit
of a fixed vector under all such changes is compact. Strong convergence
of uniformly bounded operators is uniform on a compact set.

\subsection{Interior estimates}
Fix $B>0$ with $m^2/N\le B$. Take $p\in V_N$ of norm at most one.
Then $\|L_Np\|\le B$ and $\sum b_j|\Delta p_j|^2\le B$.
On any interval $I$ at distance at least $R\ge4$ from the two ends,
\begin{equation}\label{eq:interior}
 \sup_I|p_j|\ll_B R^{-1/4},\qquad
 \|\Delta p\|_{2,I}\ll_B R^{-1/2},\qquad
 \sum_I|\Delta^2p_j|\ll_B R^{-1/2},
\end{equation}
where only differences fully inside $I$ are counted. Indeed $b_j$
is comparable with distance to the nearer end plus one on such
edges. Each index lies on a block of $\lfloor\sqrt R\rfloor$ points
at distance at least $R/2$ from both ends. Some value on that block
has modulus at most $\lfloor\sqrt R\rfloor^{-1/2}$. Cauchy--Schwarz
on the differences proves the first bound and the energy the second.
For triples use
\[
 b_j(\Delta p_j-\Delta p_{j-1})
       =-(L_Np)_j+(b_{j-1}-b_j)\Delta p_{j-1}.
\]
Since $|b_j-b_{j-1}|\le1$ and $\sum_I b_j^{-2}\ll1/R$ on the
relevant edges, Cauchy--Schwarz gives the third bound.

The same estimates hold for unit vectors of $K_a$ on any interval
in $[R,\infty)$, with $\sum(j+1)|\Delta p_j|^2\le a$ on all edges.
To see this, approximate $(p,0)$ by its projections in
Lemma~\ref{lem:strong} and pass first to fixed finite subintervals,
then to their union. In particular on any of the finite or infinite
tails under discussion, for $p,q$ in the corresponding unit ball and
$\zeta\in\T\setminus\{1\}$,
\begin{equation}\label{eq:osc}
 \left|\sum_I\zeta^j p_j\right|\ll_{B,\zeta}R^{-1/4},
 \qquad
 \left|\sum_I\zeta^j p_j q_j\right|\ll_{B,\zeta}R^{-1/2}.
\end{equation}
Apply summation by parts twice for the first bound, using the endpoint
values of $p,\Delta p$ and the second differences. For the second
bound use it once, applying Cauchy--Schwarz to the first differences
of the product. The bounds on arbitrary intervals justify the infinite
sums by the Cauchy criterion.

\begin{lemma}\label{lem:norm}
For phases $U$ write $T_U p=(U_j^2\overline{p_j})_j$.
In the following expressions $z$ is truncated on the finite grid
when necessary. One has
\begin{align}
       J_NQ_N z&\longrightarrow (k_a,k_a) \quad\text{in norm}, \label{eq:vector}\\
 J_NQ_N T_z Q_NJ_N^*&\longrightarrow
           \Pi(T_z\oplus T_z)\Pi\quad\text{in operator norm}. \label{eq:oper}
\end{align}
The limiting operator is compact. The second assertion holds with
any fixed phases $U^\pm$ with $U_j^\pm-z_j\to0$ in the two copies
and their truncations under $J_N^*$ on the finite grid.
\end{lemma}
\begin{proof}
The first estimate in \eqref{eq:osc} with $\zeta=\xi$ proves by
duality that the series $\sum_{j\ge0}\xi^jP_a e_j$ converges in norm.
Its Abel sum is \eqref{eq:abel}. The same estimate on the finite
interior bounds the cost of keeping only the first $R$ terms at
either end by $O_{B,\xi}(R^{-1/4})$. For fixed $R$ apply
\eqref{eq:strong} and then let $R\to\infty$. This proves
\eqref{eq:vector}. The linear assertion uses only $\xi\ne1$.

The involution $T_z$ is transformed on the image of $J_N$ to the
two indicated involutions. In their compressions, discarding the
interior has operator norm cost $O_{B,\xi}(R^{-1/2})$ by the second
estimate of \eqref{eq:osc} with $\zeta=\xi^2$ and real duality.
For fixed $R$ the middle factor now has finite rank, so strong
convergence on both sides gives norm convergence. This proves
\eqref{eq:oper} and compactness. The changed involutions differ
by a compact diagonal operator followed by conjugation, so the
last assertion follows by the same finite-rank approximation.
\end{proof}

\section{Correction of the phases and exact recovery}\label{sec:rec}

\subsection{A real differential}
Let $P$ be a complex orthogonal projection on a finite or countable
coordinate space and let $U$ be phases. Define, using real Hilbert
spaces for this calculation,
\[
     Ls=P(iUs),\qquad
     L^*p=\Im(\bar U p),\qquad
     LL^*=\tfrac12(I-PT_UP)\quad\text{on }\ran P .
\]
The domain of $L$ consists of real square summable sequences, and
products of sequences are coordinatewise. The last identity uses
the projection $(I-T_U)/2$ onto the tangent lines. We say that $U$
is regular for $P$ with margin $\eta>0$ if
\begin{equation}\label{eq:reg}
                    \|\Im(\bar U p)\|\ge\eta\|p\| \quad(p\in\ran P).
\end{equation}

\begin{lemma}\label{lem:correct}
Under \eqref{eq:reg}, if $v\in\ran P$ and $2\|v\|<\eta^2$, there are
phases $U'$ with $\|U'-U\|\le2\|v\|/\eta$ and
$v+P(U'-U)=0$.
\end{lemma}
\begin{proof}
The real right inverse $R=L^*(LL^*)^{-1}$ has norm at most $1/\eta$.
Write
\[
 h(s)_j=U_j\left(\frac{1+i s_j/2}{1-i s_j/2}-1\right)
                  =iU_js_j+r(s)_j .
\]
Subtracting the fractions gives $|h(s)_j|\le |s_j|$ and
$|r(s)_j-r(t)_j|\le (|s_j|+|t_j|)|s_j-t_j|/2$.
By Cauchy--Schwarz and $\|\cdot\|_2\le\|\cdot\|_1$ the map
$s\mapsto-R(v+Pr(s))$ sends the closed ball of radius $2\|v\|/\eta$
into itself with Lipschitz constant at most $2\|v\|/\eta^2<1$.
Take its fixed point and put $U'=U+h(s)$.
\end{proof}

\subsection{Interpolation in the index}
For $s\in\CC$ let
\[
                 \phi_s(t)=e^{-t/2}\sum_{l\ge0}\binom{s}{l}\frac{(-t)^l}{l!}.
\]
If $f\in L^2(0,b)$, $b>0$, set
\begin{equation}\label{eq:interpolate}
                 p(s)=\int_0^b f(t)\phi_s(t)\,dt .
\end{equation}
This entire function interpolates the associated vector $p\in K_b$
and satisfies
\begin{equation}\label{eq:type}
               |p(s)|\le C_b\|f\|_2 e^{2\sqrt{b|s|}} .
\end{equation}
Indeed, writing $R=\sqrt{|s|}\ge1$, the absolute series without the
Gaussian is majorized by
$\sum_{l\ge0} b^l\prod_{v=0}^{l-1}(R^2+v)/(l!)^2$.
For $l\le MR+1$ the product is at most $C_M R^{2l}$ by
$1+x\le e^x$. The sum of these terms is bounded by
$C_M e^{2R\sqrt b}$ by comparison with the square of an exponential
series. Past $MR$ consecutive majorants have ratio
$b(R^2+l)/(l+1)^2\le1/2$ for $M$ sufficiently large depending on $b$.
The same majorization gives local uniform convergence.

\begin{lemma}\label{lem:regular}
If $U_j-z_j\to0$ and $\xi^2\ne1$, then $\|P_aT_UP_a\|<1$.
In particular $U$ is regular for $P_a$.
\end{lemma}
\begin{proof}
For $a=0$ this is immediate. Otherwise the compression is compact
by Lemma~\ref{lem:norm}. If its norm were one, norm attainment would
give a unit $p\in K_a$ with $T_Up\in K_a$. By taking $p+T_Up$ or
$i(p-T_Up)$ there would be a nonzero fixed vector in $K_a$. For
that vector $p_j^2=U_j^2|p_j|^2$. Interpolate by
\eqref{eq:interpolate} and form
\[
               g(s)=\tfrac12\big(p(s)^2+\overline{p(\bar s)}^{\,2}\big).
\]
Every sufficiently long block of consecutive large indices contains
both a uniformly positive and a uniformly negative value of
$\Re U_j^2$. For $\xi^2$ of finite order this follows from periodicity
of $\xi^{2j}$ and zero mean. Otherwise a sufficiently long initial
segment is a fine net of the circle, as is each of its rotations.
The perturbation tends to zero.

If $g$ is nonzero, each such block gives a real zero of $g$ by
continuity, allowing a zero at either selected index. If $g$ vanishes
identically, the positive indices force a zero of $p$ in each block.
Both alternatives are impossible. By \eqref{eq:type} and Jensen's
formula at radius $2R$, each nonzero function here has only
$O(1+\sqrt R)$ zeros in $|s|\le R$, removing any zero at the origin
first. Disjoint blocks would give a linear number.
\end{proof}

\subsection{The variational limit}
A finite infimum in \eqref{eq:C} is attained. Indeed take a weakly
convergent subsequence of the bounded perturbations $U-z$ of a
minimizing sequence in $\ell^2$. Coordinatewise convergence preserves
the moduli. The affine condition \eqref{eq:limit} is weakly closed
and the norm is weakly lower semicontinuous.

Now consider any subsequence with bounded finite costs and take finite
minimizers $U^{(N)}$. The perturbations $J_N(U^{(N)}-z)$ have a
weakly convergent further subsequence with limit $(u^+,u^-)$.
Both $z+u^\pm$ have modulus one coordinatewise. By
\eqref{eq:strong}, \eqref{eq:vector} and the finite constraints,
\[
                      \Pi(u^+,u^-)=-(k_a,k_a).
\]
For example, pair the embedded equations against a fixed vector and
move the projection to that vector before passing to the limit.
Weak lower semicontinuity gives the lower bound $2\cost_a(\xi)$
for the lower limit of the costs.

Conversely, take any two finite-cost solutions $U^\pm=z+u^\pm$ of
\eqref{eq:limit}. Fill the finite array with their truncations using
$J_N^*$. Thus the right-end entry at $N-1-j$ before correction
is $\xi^{N-1}\overline{U^-_j}$. The perturbation of this array
converges after applying $J_N$ in norm to
$(u^+,u^-)$. Its residual under $Q_N$ goes to zero in norm by
\eqref{eq:strong} and \eqref{eq:vector}. By Lemmas~\ref{lem:norm}
and \ref{lem:regular} the norms of the finite compressed involutions
are bounded by a constant strictly below one for all large $N$.
Thus the finite margins are uniformly positive. Lemma~\ref{lem:correct}
corrects the moments exactly with norm change $o(1)$. Taking two
minimizers proves
\begin{equation}\label{eq:convergence}
                     C_{N,m}(\xi)\longrightarrow 2\cost_a(\xi)
\end{equation}
including the infinite case by the lower bound. In particular the
weakly converging subsequence of finite minimizers above converges
strongly when the limit cost is finite, since the squared norms then
converge to the norm squared of the limit.

The projections $P_a$ are nested and vary strongly with $a$.
The vectors $k_a$ are consistent under restriction and vary in norm.
This gives monotonicity, and the same weak subsequence argument gives
lower semicontinuity in $a$. If $\cost_a(\xi)<\infty$, fix a minimizer
$U=z+u$. The residual $P_bu+k_b$ tends to zero as $b\to a$.
The compressions $P_bT_UP_b$ are continuous in operator norm on
bounded intervals of $b$, by compressing the compact operator at
the common upper endpoint with the strongly continuous projections.
Lemmas~\ref{lem:regular} and \ref{lem:correct} give solutions at $b$
converging to $U$ in perturbation norm. This proves continuity.

\section{From sampling to the Laguerre subspaces}\label{sec:space}

For $b>0$ let $\D_b$ be the coefficient sequences in \eqref{eq:interpolate}
for smooth functions on $[0,\infty)$ supported in $[0,b)$, allowing
arbitrary values at zero. They are dense in $K_b$. We shall pair
bounded sequences with rapidly decreasing sequences, writing
$\ip{p}{U}=\sum\overline{p_j}U_j$ when it converges absolutely.

\begin{lemma}\label{lem:band}
The space $\D_b$ consists exactly of the samples $h(\sqrt j)$ of
tests \eqref{eq:pw} with bandwidth strictly below $2\sqrt b$.
If $W$ is even entire with $|W(v)|\le C e^{\tau|\Im v|}$, its
samples act by multiplication from $\D_b$ to $\D_c$, and from
$K_b$ to $K_c$, for $2\sqrt b+\tau<2\sqrt c$.
\end{lemma}
\begin{proof}
For $p\in\D_b$ let $f$ have support in $[0,T]$ with $T<b$.
Take $h(v)=p(v^2)$ in \eqref{eq:interpolate} with upper endpoint
$T$. The series gives the equation
\[
        (t\phi_s')'+(s+1/2-t/4)\phi_s=0 .
\]
For real $s>T+1$ we have
\[
 \frac{d}{dt}\left(t(\phi_s')^2+(s+1/2-t/4)\phi_s^2\right)
                              =-(\phi_s')^2-\phi_s^2/4 .
\]
The initial energy is $s+1/2$. Hence $|\phi_s|\le2$ on $[0,T]$.
Repeated integration by parts with
$\mathcal L=-\partial_t(t\partial_t)+t/4-1/2$ gives
$s^k p(s)=\int_0^T(\mathcal L^k f)\phi_s\,dt$.
Boundary terms at zero vanish because of the factor $t$.
Thus $h$ decreases rapidly on the real axis. Choose
$2\sqrt T<\sigma<2\sqrt b$. By \eqref{eq:type} the functions
$v^L h(v)e^{\pm i\sigma v}$, with the sign giving decay on the
imaginary ray in question, are bounded on the bounding rays of each
quadrant. They have growth at most exponential, so the
Phragm\'en--Lindel\"of principle in the quadrant applies. Taking
$L=0$ as well proves \eqref{eq:pw}.

Conversely, for a test $h$ with $\sigma<2\sqrt T<2\sqrt b$ the
sequence of samples is in $K_T$. Indeed take $m^2/N\to T$.
Lemma~\ref{lem:approx} for small fixed $s>0$ gives an exponentially
small projection error for the first $N$ samples, even in norm.
Under $I_N$ the samples converge in norm to the whole sequence in
the first copy and zero in the second. Lemma~\ref{lem:strong}
therefore fixes that sequence under $P_T$. Its Laguerre synthesis
is smooth up to zero. For each fixed derivative order $k$ the
generating formula \eqref{eq:gen} on $|w|=1-1/(j+2)$ gives
$\sup_{t\ge0}|\phi_j^{(k)}(t)|\ll_k (j+2)^{k+1}$ by Cauchy's
estimate, using $|S_t(w)|\le1$. Thus the rapidly decreasing
coefficients allow termwise differentiation, and the resulting
smooth function vanishes past $T$. This proves the converse.
Multiplication preserves the bounds with the sum of the bandwidths.
For $K_b$ conclude by density and boundedness of the sampled multiplier.
\end{proof}

A phase sequence $U$ will be said to have gap $b$ if
\begin{equation}\label{eq:gap}
                   \ip{p}{U}=0 \qquad (p\in\D_b).
\end{equation}
The square signs have gap $\area$ by Lemmas~\ref{lem:dual} and
\ref{lem:band}. A finite-cost solution at $b$ has gap $b$ by
\eqref{eq:limit} and the norm convergent series in Lemma~\ref{lem:norm}.
At $b=\area$ normalization then forces a constant phase times $y$
by Lemma~\ref{lem:dual} and conjugation of the tests. Its ratios
are real, whereas $U_j-z_j\to0$ forces $U_{j+1}/U_j\to\xi$. Thus
$\cost_a(\xi)=\infty$ for $a\ge\area$.

\subsection{A cost lower bound}
For $a<\area$ near the endpoint put $\delta=\pi-2\sqrt a$. In
\eqref{eq:test} for $H_1$ multiply the density by a smooth even
cutoff equal to one for $|t|\le\pi-3\delta$, zero for
$|t|\ge\pi-2\delta$, with derivatives of order $k$ bounded by
$C_k\delta^{-k}$. The new transform is a test of bandwidth below
$2\sqrt a$. The removed density has integral norm $O(\delta^3)$
and its distributional third derivative has bounded total variation.
Indeed the density vanishes quadratically at $\pm\pi$ and the
one-sided second derivatives there are bounded. On the two strips
the product rule bounds the ordinary third derivative by $O(1/\delta)$.
Thus the Fourier transform of the difference is
$O(\min(\delta^3,|v|^{-3}))$ and the sum of its absolute samples at
$\sqrt j$ is $O(\delta)$ by splitting at $j=\delta^{-2}$.

For any finite-cost solution $U$ at $a$ put $v=U/U_0$. The
trimmed test vanishes against $v$. Taking real parts as in
\eqref{eq:mass} gives
\[
             \sum_{j\ge1}|H_1(\sqrt j)|\,|v_j-y_j|^2\ll\delta .
\]
Let $L=\kappa/\delta$, with $\kappa>0$ a small absolute constant.
Consider the indices in $E$ with $\sqrt j\in[l+1/4,l+3/4]$ for
integers $L\le l\le2L$. There are $\gg L^2$ of them and on them
$|H_1(\sqrt j)|\gg L^{-3}$. Consequently
$\|U-U_0y\|_{2,E}^2\ll L^3\delta$. On each interval the signs are
constant, so $|\sum_E y_j\bar\xi^j|\ll_\xi L$ and
$\|U_0y-z\|_{2,E}^2\gg L^2$ for all sufficiently large $L$ depending
on $\xi$. Choosing $\kappa$ small and applying the reverse triangle
inequality proves \eqref{eq:costlower}.

\section{A regular sequence below the critical bandwidth}\label{sec:smooth}

The square signs are real. For every positive $b$ the real vectors
in $K_b$ therefore give zero in the left side of \eqref{eq:reg}
at $U=y$. We need a perturbation whose differential is bounded
below on these directions while its residual is smaller than the
square of that bound.

\begin{proposition}\label{prop:regular}
For every $0<b<\area$ there exist phases with gap $b$ which are
regular for $P_b$.
\end{proposition}
\begin{proof}
Choose $\rho>0$ with $2\sqrt b+4\rho<\pi$ and fix $c>b$ such that
$2\sqrt b+2\rho<2\sqrt c$. For integers $k\ge2$ put
\[
           W(v)=(1-\sinc^2(\rho v/k))^k,\qquad w_j=W(\sqrt j).
\]
The Fourier representation of sinc as the transform of a uniform
probability measure shows that $W$ is the transform of a signed
measure supported on $[-2\rho,2\rho]$ with variation at most $2^k$.
Its Taylor series starts at degree $2k$. We have $0\le w_j\le1$ and
\[
          1-w_j\le \min(1,k^3/(\rho^2j))\quad(j>0),
          \qquad \|1-w\|_2\ll_\rho k^{3/2}.
\]
By Lemma~\ref{lem:band}, $wK_b\subset K_c$. Both $y$ and $w^2 y$
annihilate $\D_b$ by \eqref{eq:square}, since multiplying tests by
$W^2$ leaves their bandwidth below $\pi$.

\smallskip
\noindent\emph{A lower bound for the multiplier.}
For a fixed $D>0$ independent of $k$ one has
\begin{equation}\label{eq:mult}
                         \|wp\|\ge e^{-Dk}\|p\| \qquad(p\in K_b).
\end{equation}
Indeed for $j\ge J=\lceil4k^2/\rho^2\rceil$ one has $w_j\ge(3/4)^k$.
Consider the first $J$ columns of the isometry of multiplication by
$S_b$ in Taylor coordinates. Their top $J$ rows form a lower triangular
matrix $A$ whose inverse is truncated multiplication by $1/S_b$.
The bottom block has norm at most one. By $p\perp S_bH^2$,
\[
       \|A^*p_{<J}\|\le\|p_{\ge J}\|,\qquad
       \|p\|\le (1+\|A^{-1}\|)\|p_{\ge J}\| .
\]
On $|v|=1-1/\sqrt J$ for $J\ge4$, Cauchy's estimate bounds the
first $J$ coefficients of $1/S_b$ by $\exp((b+2)\sqrt J)$.
Hence $\|A^{-1}\|\le J\exp((b+2)\sqrt J)$, giving \eqref{eq:mult}.

\smallskip
\noindent\emph{The alternating residual.}
Put $\epsilon_j=(-1)^j$. The projected series $P_b\epsilon$ converges
in norm by the linear estimate in \eqref{eq:osc}. Its transform on
$[0,b]$ is $1/2$ by \eqref{eq:abel}. The projected series for
$w\epsilon$ also converges since $w-1\in\ell^2$. We claim
\begin{equation}\label{eq:super}
                         \|P_b(w\epsilon)\|\le (C/k)^k.
\end{equation}
For $s>0$, $0\le t\le b$, the generating function is
\[
 G(s,t)=\sum_{j\ge0}(-1)^j e^{-sj}\phi_j(t)
       =\frac{1}{1+e^{-s}}
          \exp\left(-\frac{t(1-e^{-s})}{2(1+e^{-s})}\right).
\]
The right hand side extends analytically to $|s|<\pi$.
On circles of radius one about $0<s\le1$ it is uniformly bounded
by $C_b$. Thus the damped sums with the additional factor $j^l$
have modulus bounded by $C_b l!$, by differentiation in $s$.
Write $W(v)=\sum_{l\ge k}d_l v^{2l}$. Its Fourier representation
gives $|d_l|\le2^k(2\rho)^{2l}/(2l)!$.
Expand $W$ first in the damped sum. The interchange is absolute
for fixed $s>0$ by the summability of $e^{-sj+2\rho\sqrt j}$ and
the boundedness of $\phi_j$ on $[0,b]$ from the energy estimate
in Lemma~\ref{lem:band}. It follows that
\[
 \left|\sum_{j\ge0}(-1)^j e^{-sj}w_j\phi_j(t)\right|
       \le C_b 2^k\sum_{l\ge k}\frac{(2\rho)^{2l}l!}{(2l)!}
       \le(C'/k)^k ,
\]
using $l!/(2l)!\le l^{-l}$. The norm Abel limit proves
\eqref{eq:super} after changing the constant.

\smallskip
\noindent\emph{Separation of the two tangent directions.}
The operator $P_b\diag(\epsilon y)P_c$ is compact.
For unit vectors $p\in K_c$, $q\in K_b$ sum
$\epsilon_j y_j p_j\overline{q_j}$ by parts over $j\ge R$.
The boundary and differences of $p_j\overline{q_j}$ cost
$O_{b,c}(R^{-1/2})$ as in \eqref{eq:osc}. Taking product values at
the new index in the differences involving $y$, only the positive
squares contribute. On disjoint intervals starting at those squares,
\[
 |p_{l^2}|^2\le \frac2l\sum_{j=l^2}^{l^2+l-1}|p_j|^2
                  +2l\sum_{j=l^2}^{l^2+l-2}|\Delta p_j|^2 .
\]
This follows by comparing the first value to each value on the
interval and averaging. The energy bound after \eqref{eq:interior}
gives $\sum_{l^2\ge R}|p_{l^2}|^2\ll_c R^{-1/2}$ since
$l/(j+1)\le1/l$ there. The same holds for $q$, and Cauchy--Schwarz
proves the tail bound, hence compactness by truncation.

The unit vectors $wp/\|wp\|$ for $0\ne p\in K_b$ belong to $K_c$
and tend weakly to zero uniformly over the choices of $p$ as $k\to\infty$.
Indeed each fixed coordinate is bounded by
$e^{Dk}(C_j/k^2)^k$ by \eqref{eq:mult} and the Taylor expansion at
zero. Approximation by finite coordinate vectors gives the assertion.
By compactness we obtain
\begin{equation}\label{eq:trans}
       |\ip{q}{\epsilon y w p}|\le o(1)\|q\|\|wp\|
                                      \qquad(p,q\in K_b).
\end{equation}

\smallskip
\noindent\emph{Correction.}
Fix $M>4D+4$ and set $\lambda=e^{-Mk}$. Use the phases
\[
     X_j=y_j(1-\lambda w_j^2/2)
             +i\epsilon_j\sqrt\lambda\,w_j\sqrt{1-\lambda w_j^2/4}.
\]
They have modulus one by squaring the real and imaginary parts.
The real part annihilates $\D_b$. The pairing $\ip{p}{X}$ on $\D_b$
is represented by a vector $v_k\in K_b$ with
\begin{equation}\label{eq:res}
       \|v_k\|\le\sqrt\lambda(C/k)^k+C'\lambda^{3/2}(1+k^{3/2}).
\end{equation}
For the leading imaginary term use \eqref{eq:super}. For the remainder,
$R(x)=x(\sqrt{1-\lambda x^2/4}-1)$ has both value and derivative
$O(\lambda)$ on $[0,1]$. Thus $R(w)-R(1)$ has norm
$O_\rho(\lambda k^{3/2})$ and the constant term pairs through
$P_b\epsilon$. This proves the representation on summable tests
without applying a Hilbert projection to an unrestricted bounded
sequence.

For $p=u+iv\in K_b$ with $u,v$ real, both parts belong to $K_b$ and
\[
       \Im(\bar X p)
        =y(1-\lambda w^2/2)v
              -\epsilon\sqrt\lambda\, w\sqrt{1-\lambda w^2/4}\,u .
\]
By \eqref{eq:trans} the squared norm after replacing the two factors
$1+O(\lambda)$ by one is at least
$(1-o(1))(\|v\|^2+\lambda\|wu\|^2)$.
The replacement changes the vector by at most
$O(\lambda)(\|v\|+\sqrt\lambda\|wu\|)$.
By \eqref{eq:mult}, for large $k$ the regularity margin is at least
$\eta_k=\sqrt\lambda e^{-Dk}/2$. Equation \eqref{eq:res} gives
$\|v_k\|=o(\eta_k^2)$ by the choice of $M$.
Lemma~\ref{lem:correct} with projection $P_b$ now produces phases
$Y$ satisfying \eqref{eq:gap} since $P_b(Y-X)=-v_k$. The change
in supremum norm is at most its $\ell^2$ norm, which is $o(\eta_k)$.
Thus the new margin is at least $\eta_k/2$. Fixing one sufficiently
large $k$ completes the proof.
\end{proof}

\section{Joining the regular phases to the geometric sequence}\label{sec:splice}

\begin{proposition}\label{prop:splice}
If phases $Y$ have gap $a>0$ and are regular for $P_a$, then
$\cost_b(\xi)<\infty$ for $0<b<a$ and every $\xi\in\T$ with
$\xi^2\ne1$.
\end{proposition}
\begin{proof}
Choose $0<\sigma<2(\sqrt a-\sqrt b)$ and a nonnegative even Schwartz
function $K$ of integral one and bandwidth at most $\sigma$, obtained
by squaring a nonzero real even test of half the bandwidth and
normalizing. Let $g_T=K*\id_{[-T,T]}$. It is a test with this
bandwidth for each fixed $T$, and takes values in $[0,1]$ on the
real axis. By Lemma~\ref{lem:band}, multiplication by $g_T(\sqrt j)$
takes $\D_b$ to $\D_a$. Consequently
\[
                        P_b\big((g_T(\sqrt j)Y_j)_j\big)=0
\]
by density, since the sequence being projected is square summable.

Put $R=T^2$ and $I=[(T-\sqrt T)^2,(T+\sqrt T)^2]\cap\N$ for large $T$.
Retain the samples of $g_T$ on $I$, replacing them by one below and
zero above it, and call the resulting weights $g_j$.
The change has $\ell^2$ norm decreasing faster than any fixed inverse
power of $T$. Indeed the pointwise loss is bounded by the Schwartz
tail beyond $|\sqrt j-T|$ and there are $O(1+x)$ indices per strip
$x\le\sqrt j<x+1$. The weights have total variation at most four
since $\int |g_T'|\le2$. By summation by parts against the
norm-convergent series $\sum z_j P_b e_j$,
$P_b(gz)=k_b+o(1)$. Thus
\begin{equation}\label{eq:taper}
                         P_b(g(Y-z))+k_b=o(1).
\end{equation}

We use an elementary rounding fact. Given ordered vectors $v_j$
in the Euclidean ball of radius $D$ in $\RR^d$ and weights
$0\le g_j\le1$, one can choose $e_j\in\{0,1\}$ so every prefix sum
of $(e_j-g_j)v_j$ has norm at most $dD$. Process the vectors in
order. Freeze integral weights. Whenever more than $d$ fractional
weights remain, move along a real linear dependence preserving the
vector sum until a weight reaches an endpoint. At the end round
the remaining fractional weights arbitrarily. Each prefix total
was exact when processed, and only its at most $d$ then-fractional
weights can subsequently change.

On $I$ apply this in four real dimensions to
$(Y_j-z_j,Y_j^2-z_j^2)$. Outside $I$ put $e_j=g_j$. The phases
$Z=eY+(1-e)z$ differ from $z$ on a finite set. For unit $p\in K_b$,
summation by parts against the first component gives
\begin{align*}
 \left|\sum_I\bar p_j(e_j-g_j)(Y_j-z_j)\right|
      &\ll\sup_I |p_j|+\sqrt{|I|}\,\|\Delta p\|_{2,I}
        \ll_b R^{-1/8},
\end{align*}
since $|I|=O(R^{3/4})$ and \eqref{eq:interior} applies with a
constant multiple of $R$. Thus $P_b(Z-z)+k_b=o(1)$ by
\eqref{eq:taper}. With $\bar p_j^2$ and the second component the
bound is $O_b(R^{-1/2})$ by Cauchy--Schwarz on differences of squares.
Since $2(\Im(\bar Z_jp_j))^2=|p_j|^2-\Re(Z_j^2\bar p_j^2)$,
the tangent quadratic form for $Z$ therefore differs by $o(1)$
from the weighted sum of those for $Y,z$, uniformly in $p$.

Let $\omega=\sum_j(1-g_j)|p_j|^2$. The geometric contribution is
$\omega/2+O_{b,\xi}(R^{-1/2})$ by \eqref{eq:osc} with $\zeta=\xi^2$
and the bounded variation of $g$. If $\eta$ is the margin for $Y$,
its weighted contribution is at least $\max(0,\eta^2-\omega)$
since $K_b\subset K_a$. The sum is at least $\eta^2/2-o(1)$.
For all sufficiently large $T$, Lemma~\ref{lem:correct} thus corrects
the residual exactly by a change in $\ell^2$. Taking a single such
$T$ gives the finite-cost solution by \eqref{eq:limit}.
\end{proof}

\begin{proof}[Completion of the limiting results]
For $0<b<\area$ take $b<a<\area$. Proposition~\ref{prop:regular}
at $a$ and Proposition~\ref{prop:splice} give $\cost_b(\xi)<\infty$.
At $b=0$ the cost is zero. The converse and \eqref{eq:costlower}
were proved in Section~\ref{sec:space}. Together with
Section~\ref{sec:rec} this proves Theorem~\ref{costth}.
Now take $m=\lfloor\sqrt{bN}\rfloor$ in \eqref{eq:convergence}.
For every fixed $b<\area$ all sufficiently large lengths give
finite costs. Sending $b\uparrow\area$ after the lower limit in $N$
proves the lower half of Theorem~\ref{main}. The limiting upper
bound and the two profiles were proved in Section~\ref{sec:dual}.
\end{proof}

\appendix

\section{Strict inequality at all sufficiently large lengths}\label{sec:strict}

This appendix proves the remaining assertion of Theorem~\ref{main}.
It uses only the identities of Section~\ref{sec:dual}. Write $H=H_1$,
$M=(\pi/2)\sqrt N$, $m=\lceil M\rceil$, $r=m/M=1+h$, so
$0\le h\le1/M$. For $m\ge2$ set
\[
 \theta(x)=2\arcsin\sqrt{x/N},\qquad
 a_m=N\sin^2(\pi/(2m)),\qquad
 P_m(x)=\frac{U_{m-1}(1-2x/N)}{m(1-x/a_m)},
\]
where $U_{m-1}(\cos\theta)=\sin(m\theta)/\sin\theta$.
The zero at $a_m$ cancels, so this is a real polynomial of degree
$m-2$ with $P_m(0)=1$. We prove
\begin{equation}\label{eq:strict}
               \sum_{j=1}^{N-1}|P_m(j)|=1-2h+o(N^{-1/2}).
\end{equation}
The error is uniform in the rounding of $M$. One additional degree
will give strictness even when $h$ is very small.

\subsection{An endpoint derivative}
In ordinary integer order one has
\begin{equation}\label{eq:der}
                        \sum_{j\ge1}y_j\sqrt j\, H'(\sqrt j)=2 .
\end{equation}
For $3/4<s<1$, $\sum_{j\ge0} y_j H(s\sqrt j)=0$ by
Lemma~\ref{lem:dual} and a smoothing factor tending to one inside
the available bandwidth. The endpoint in \eqref{eq:der} requires
a separate argument. Put
\[
 \mathcal B_n(s)=\sum_{n^2\le j<(n+1)^2}y_j\sqrt j\,H'(s\sqrt j),\qquad
                \alpha=\pi(s-1).
\]
Uniformly for $3/4\le s\le1$ the leading term of
$\sqrt j\,H'(s\sqrt j)$ is $-\cos(\pi s\sqrt j)/(s^3 j)$ with
error $O(j^{-3/2})$ for large $j$. Replacing the sum of
$\cos(\pi s\sqrt j)/j$ on a square interval by its integral costs
$O(n^{-2})$, by integrating the absolute first derivative and
including the endpoint. Substitute $\sqrt x=n+u$ and replace
$1/(n+u)$ by $1/n$. This gives
\begin{equation}\label{eq:jump}
 \mathcal B_n(s)=-\frac{2}{\pi s^4 n}
       \big(\sin(n\alpha+\pi s)-\sin(n\alpha)\big)+E_n(s),
              \qquad |E_n(s)|\le C/n^2 .
\end{equation}
Increase $C$ on the finitely many initial intervals, where the
removable values ensure continuity.

The derivative series over whole intervals converges locally uniformly
for $3/4<s<1$ by Dirichlet's test. The cost of a partial interval is
$O(1/n)$ uniformly. Thus the sum of $\mathcal B_n(s)$ is the derivative zero
there. As $\alpha\uparrow0$,
\[
 \sum_{n\ge1}\frac{\sin(n\alpha)}n\longrightarrow-\pi/2,\qquad
 \sum_{n\ge1}\frac{\cos(n\alpha)}n
                       =-\log(2|\sin(\alpha/2)|)
\]
by radial limits of $-\log(1-w)$. Thus the sum of the explicit
terms in \eqref{eq:jump} tends to $-2$, using
$\cos(\pi s)-1\to-2$ and $\sin(\pi s)\log|\alpha|\to0$.
At $s=1$ those explicit terms vanish individually, while the $E_n$
are uniformly summable and continuous. This proves \eqref{eq:der}.

\subsection{Expansion at the first end}
Let $J=\lceil N^{11/20}\rceil$. We claim
\begin{equation}\label{eq:head}
 \sum_{1\le j<J}|P_m(j)|=
 \sum_{1\le j<J}|H(\sqrt j)|
       -h\sum_{1\le j<J}y_j\sqrt j\,H'(\sqrt j)+o(N^{-1/2}).
\end{equation}
At $j=1$, $P_m(1)=H(r)+O(1/N)$. Indeed, with
$v=m\theta(1)/\pi=r+O(1/N)$ one has
\[
 P_m(1)= H(v)\,\frac{\theta(1)}{\sin\theta(1)}
   \frac{1-v^2}{1-\sin^2(v\pi/(2m))/\sin^2(\pi/(2m))}.
\]
The last quotient is $1+O(1/N)$ even across $v=1$ by differentiating
the sine series in $v^2$ on a fixed neighborhood. Positivity near
one gives the claimed expansion there.

For $2\le j<J$ write
\[
 B_j=2m\big(\arcsin\sqrt{j/N}-\sqrt{j/N}\big),\quad
 d_j=\pi h\sqrt j+B_j,\quad
 A_j(s)=\frac{1}{\pi s\sqrt j(s^2j-1)} .
\]
Uniformly,
$0\le d_j\ll\sqrt{j/N}+j^{3/2}/N=o(1)$.
Since $a_m=r^{-2}(1+O(1/N))$ and
$\sin\theta(j)=2\sqrt{j/N}\sqrt{1-j/N}$,
\[
                P_m(j)=-A_j(r)\sin(\pi\sqrt j+d_j)(1+O(j/N)).
\]
The total amplitude error is $O(\sqrt J/N)$.
The first two derivatives of $A_j(s)$ on $1\le s\le 1+1/M$ are
$O(j^{-3/2})$, giving
\begin{align*}
 P_m(j)&=H(\sqrt j)+h\sqrt j\,H'(\sqrt j)-A_j(1)B_j\cos(\pi\sqrt j)+e_j,\\
 \sum_{2\le j<J}|e_j|&\ll\sqrt J/N+J^{5/2}/N^2=o(N^{-1/2}).
\end{align*}
The error follows by summing $O(j^{-3/2}(h^2+d_j^2))$ in addition
to the amplitude error.

Use the sign $-y_j$ in taking absolute values, with the right-hand
convention at squares. A mismatch is possible only when the
increment crosses the next square in phase. On
$n^2\le j<(n+1)^2$ the increment is at most
$D_n=C(n/\sqrt N+n^3/N)$ for an absolute $C$. Each crossed index
has $1\le(n+1)^2-j\ll nD_n$ and costs $O(n^{-3}D_n)$ since the
sine is then small. The total change is at most
\[
          C'\sum_{n\le\sqrt J} n^{-2}D_n^2
                  \ll \sqrt J/N+J^{5/2}/N^2=o(N^{-1/2}).
\]
Finally $A_j(1)B_j=r/(6N)+O(1/(jN)+j/N^2)$ by the arcsine series.
The sum of $y_j\cos(\pi\sqrt j)$ up to $J$ is $O(\sqrt J)$.
On each complete square interval the corresponding integral is
$\int_0^1 2(n+u)\cos(\pi u)\,du=-4/\pi^2$ with bounded variation
error $O(1)$, and the last partial interval has $O(\sqrt J)$ terms.
The summed curvature contribution is therefore
$O(\sqrt J/N+\log(J)/N+J^2/N^2)=o(N^{-1/2})$.
This proves \eqref{eq:head}.

\subsection{The tail and the final test}
For $J\le j<N$ put
$g(x)=x^{-3/2}(1-x/N)^{-1/2}$ and $f(x)=m\theta(x)$. We have
\[
             |P_m(j)|=\pi^{-1}g(j)|\sin f(j)|
                         (1+O(N^{-1/2}+1/j)).
\]
The sum of $g(j)$ is $O(1/\sqrt J)$ by splitting at $N/2$, so
the relative errors contribute $o(N^{-1/2})$. The sum of
$g(j)|\sin f(j)|$ differs from the integral on $[J,N-1]$ by
$O(1/J+\log(N)/N)$. Indeed $g$ has a single minimum, so its
variation is $O(J^{-3/2}+1/N)$, and $g|f'|$ is $O(x^{-2})$
up to $N/2$ and $O(1/(N(N-x)))$ thereafter, using
$f'=m/\sqrt{x(N-x)}$. Both endpoint values fit the estimate.
Integrating against a bounded primitive of $|\sin t|-2/\pi$
shows that the oscillatory integral differs from its mean by
$O(1/J)$ since $g/f'=\sqrt N/(mx)$ is decreasing. The missing
mean integral over $[N-1,N]$ is $O(1/N)$. Now
\[
       \int_J^N g(x)\,dx
           =\frac{2\sqrt{1-J/N}}{\sqrt J}
           =\frac2{\sqrt J}+O(\sqrt J/N).
\]
Hence $\sum_{J\le j<N}|P_m(j)|=4/(\pi^2\sqrt J)+o(N^{-1/2})$.
The same mean argument on $[J,\infty)$ for $g(x)=x^{-3/2}$,
$f(x)=\pi\sqrt x$, using $1/(j-1)=j^{-1}(1+O(1/j))$,
gives $\sum_{j\ge J}|H(\sqrt j)|=4/(\pi^2\sqrt J)+O(1/J)$.
Since $J/\sqrt N\to\infty$, combining the two tails with
\eqref{eq:head}, \eqref{eq:der} and \eqref{eq:mass} proves
\eqref{eq:strict}.

On $[N/4,N/2]$ the same integration gives absolute $P_m$ mass
$4(\sqrt3-1)/(\pi^2\sqrt N)+O(1/N)$. The linear factor
$1-2x/N$ has absolute value at most $1/2$ there and at most one
on the whole grid. By \eqref{eq:strict} and $h\ge0$, the polynomial
$Q(x)=(1-2x/N)P_m(x)$ of degree $m-1$ thus satisfies
\[
                     \sum_{j=1}^{N-1}|Q(j)|<1=Q(0)
\]
for all sufficiently large $N$. Its moment equation is impossible
for the disk class. This gives $\length_*(N)\le m-1<M$, completing
Theorem~\ref{main}. \hfill$\square$

\section*{Scope and research provenance}
The asymptotic constructions here give no effective starting length.
The separate elementary construction in \cite{M} gives multiplicity
at least $m$ whenever $N\ge32m^2$ and includes a Lean verification
of that bound. The sharp results in the present paper have written
proofs only. The same square signs occur in the extremal radial
problem for power series \cite{R}, related to \cite{G}.

OpenAI Codex contributed extensively to the mathematical exploration,
proofs, checking and writing. The manuscript is primarily AI-generated
and has not undergone human review. No numerical experiments are
required for the proofs.

\end{document}